\documentclass[11pt,a4paper,reqno,oneside]{amsart}
\usepackage[hmargin=27mm,vmargin=25mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{amssymb,mathtools}
\AddToHook{env/eqnarray/begin}{\setlength{\arraycolsep}{.14em}}
\AddToHook{env/eqnarray*/begin}{\setlength{\arraycolsep}{.14em}}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Failure of the operator approximation property for noncommutative L\_(2d/(d-1))-spaces of SL\_(2d-1)(R) lattices, d >= 3},
  pdfauthor={Ran Xu},pdfkeywords={operator approximation property, noncommutative Lp-space, Schur multiplier, Schatten class, higher rank lattice}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\gap}{gap}
\DeclareMathOperator{\id}{id}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\N}{\mathbb N}
\DeclareMathOperator{\supp}{supp}
\newcommand{\mn}[1]{\lVert #1\rVert_{B(\ell_2^n)}}
\newcommand{\sn}[2]{\lVert #1\rVert_{S_{#2}(L_2(X))}}
\newcommand{\eqby}[1]{\overset{\eqref{#1}}{=}}
\newcommand{\leby}[1]{\overset{\eqref{#1}}{\le}}
\newcommand{\LG}{\mathcal L(\Gamma)}
\newcommand{\D}{\mathsf D}
\newcommand{\mpn}{\mathfrak m_p}

\title[Failure of the operator approximation property]{%
Failure of the operator approximation property\\[2pt]
for noncommutative \(L_{2d/(d-1)}\)-spaces\\[2pt]
of \(\SL_{2d-1}(\R)\) lattices, \(d\ge3\)}
\author{Ran Xu}
\address[Ran Xu]{Institute for Advanced Study in Mathematics,
  Harbin Institute of Technology, Harbin 150001, China}
\email{xxurann@stu.hit.edu.cn}
\date{}


\begin{document}

\begin{abstract}
Let \(d\ge3\) be an integer and let \(\Gamma\) be a lattice in
\(\SL_{2d-1}(\R)\). Lafforgue and de la Salle proved that
\(L_p(\LG)\) fails the operator approximation property for
\(1<p<4/3\) or \(4<p<\infty\)
(\href{https://doi.org/10.1215/00127094-1443478}{\emph{Duke Math. J.}
\textbf{160} (2011)}, Theorem~B).
We prove that the property also fails at \(p=2d/(d-1)\).
For \(\Gamma=\SL_{2d-1}(\Z)\), this answers the second part of
de la Salle's Question~1.1 in the negative (\href{https://arxiv.org/html/2602.14623v1\#S1}{arXiv:2602.14623v1}, 2026).
\end{abstract}
\maketitle
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}

\section{Introduction}

Let \(\Gamma\) be a discrete group and let \(\LG\) denote its group
von Neumann algebra with the canonical trace. For which \(1<p<\infty\)
does the noncommutative space \(L_p(\LG)\) have the operator
approximation property (OAP)?

For \(\Gamma=\SL_n(\Z)\), \(n\ge3\), Lafforgue and de la Salle
\cite[Theorem~B]{LdS} proved that the OAP fails outside \([4/3,4]\).
For odd \(n=2d-1\), de Laat and de la Salle
\cite[Lemma~2.1 and Theorem~4.1]{dLdS} obtained the necessary condition
\begin{equation}\label{eq:old}
 L_p\bigl(\mathcal L(\SL_{2d-1}(\Z))\bigr)\text{ has the OAP}
 \quad\Longrightarrow\quad
 \left|\frac1p-\frac12\right|\le\frac1{2d},
 \qquad \forall\,d\in\N,\ d\ge2 .
\end{equation}
Here one takes \(r=2d-1\) and \(n=d+1\) in the notation of
\cite[Theorem~4.1]{dLdS}. In the second part of
\cite[Question~1.1]{question}, de la Salle asked whether the
converse of \eqref{eq:old} holds. Equivalently, 
\[ \text{does the OAP hold   for
every }
 p\in \left[\frac{2d}{d+1},\,\frac{2d}{d-1}\right]\,?
\]

For \(d=2\), Lai and Liu \cite[Theorem~A]{LL} constructed a single
sequence of finitely supported Fourier multipliers on \(\SL_3(\Z)\)
giving completely contractive approximations to the identity for
every \(4/3\le p\le4\). Together with \cite[Theorem~B]{LdS},
their result gives the exact range \cite[Corollary~B]{LL}
\[
 L_p\bigl(\mathcal L(\SL_3(\Z))\bigr)\text{ has the OAP}
 \quad\Longleftrightarrow\quad \frac43\le p\le4,
 \qquad \forall\,1<p<\infty .
\]
For \(d\ge3\), the upper endpoint alone rules out the converse of \eqref{eq:old}.

\begin{theorem}\label{thm:main}
Let \(d\in\N\), \(d\ge3\), and let \(\Gamma\) be a lattice in
\(\SL_{2d-1}(\R)\). Then \(L_{2d/(d-1)}(\LG)\) fails the operator
approximation property.
\end{theorem}

Taking \(\Gamma=\SL_{2d-1}(\Z)\) gives a negative answer to the
second part of \cite[Question~1.1]{question}, since
\[
 \left|\frac{d-1}{2d}-\frac12\right|=\frac1{2d},
 \qquad\forall\,d\in\N,\ d\ge3 .
\]

The estimate for spherical averages in
\cite[Proposition~3.1]{dLdS} requires \(p>2+2/(d-1)\).
Our exponent \(p=2d/(d-1)\) gives equality. To see how the number
of variables enters the proof, consider the relation
\[
 s+t+x\cdot y=\delta,\qquad x,y\in\R^m,\quad s,t,\delta\in\R .
\]
We compare averages over two such level sets. In the estimate for
the difference of the averaging operators, each frequency \(j\ne0\)
contributes at most \(C_d|j|^{-m(p-2)/2}\) to the \(p\)-th power
of the Schatten norm (Lemmas~\ref{lem:fourier} and~\ref{lem:DN}).
At \(p=2d/(d-1)\),
\begin{equation}\label{eq:power}
 \frac{(d-1)(p-2)}2=1,\qquad
 \frac{(2d-3)(p-2)}2=\frac{2d-3}{d-1}>1,
 \qquad \forall\,d\ge3 .
\end{equation}
Thus \(m=2d-3\) gives a convergent series. For \(n=2d-1\), the
condition \((n-2)(p-2)/2>1\) amounts to \(p>2(n-1)/(n-2)\).
Parcet \cite[Conjecture~3.5]{Parcet} conjectured that
\(2(n-1)/(n-2)\) is the Schur critical index of \(\SL_n(\R)\).

Our proof uses the passage from the OAP to Schur multipliers due to
Lafforgue and de la Salle \cite{LdS}. In Section~\ref{sec:OAP} we show
that it suffices to control the change in a smoothed multiplier when
two consecutive diagonal entries are multiplied by \(e\) and \(e^{-1}\).
In Section~\ref{sec:schur} we adapt the estimates over finite quotient
rings in \cite[Lemmas~4.7--4.9]{LdS} to averages over real variables.
The main point is to use all the coordinates on both sides of the
chosen pair. For the \(q\)-th and \((q+1)\)-st entries, the number of
available coordinates is
\[
 (q-1)+(n-q-1)=n-2=2d-3,\qquad \forall\,1\le q<n .
\]

\section{The operator approximation property}\label{sec:OAP}

Fix an integer \(d\ge3\) and put
\[
 n=2d-1,\qquad m=n-2,\qquad p=\frac{2d}{d-1},\qquad G=\SL_n(\R).
\]
Throughout the proof, \(\Gamma\) is any lattice in \(G\), that is,
a discrete subgroup for which \(G/\Gamma\) has finite invariant volume.
We take \(\N=\{1,2,\ldots\}\). Matrix indices and Fourier frequencies
are integers. The constants \(C,c>0\) may change from line to line.
They depend only on \(d\) and on the fixed function \(\eta\) below.

Let \((\delta_h)_{h\in\Gamma}\) be the standard basis of
\(\ell_2(\Gamma)\), and write \(I\) for the identity matrix.
We use the left regular representation and the canonical trace
\[
 \begin{alignedat}{2}
 \lambda_g\delta_h&=\delta_{gh},&\qquad &\forall\,g,h\in\Gamma,\\
 \LG&=\{\lambda_g:g\in\Gamma\}'',\\
 \tau(x)&=\langle x\delta_I,\delta_I\rangle_{\ell_2(\Gamma)},
 &\qquad &\forall\,x\in\LG .
 \end{alignedat}
\]
The completion \(L_p(\LG)\) carries its natural operator space structure
and has norm
\[
 \|x\|_{L_p(\LG)}=\tau(|x|^p)^{1/p},\qquad \forall\,x\in\LG .
\]
Let \(\mathcal K\) be the algebra of compact operators on \(\ell_2\).
An operator space \(E\) has the OAP if there is a net of finite-rank
completely bounded maps \(T_i:E\to E\) such that
\[
 \lim_i\|(\id_{\mathcal K}\otimes T_i)z-z\|_{\mathcal K\otimes_{\min}E}=0,
 \qquad\forall\,z\in\mathcal K\otimes_{\min}E .
\]

We shall measure the norms of Schur multipliers on finite matrices.
For a Hilbert space \(H\), write \(S_r(H)\) for the Schatten class.
For \(a,b\in\N\), put \(S_r^{a\times b}=S_r(\ell_2^b,\ell_2^a)\).
We use the unnormalized trace, so that
\[
 \|A\|_{S_r(H)}^r=\Tr_H(|A|^r),\qquad
 \forall\,1\le r<\infty,\quad \forall\,A\in S_r(H).
\]
For \(f\in C_0(G)\), let
\begin{equation}\label{eq:finite}
 \mpn(f)=
 \sup_{\substack{a,b\in\N,\ g_1,\ldots,g_a,h_1,\ldots,h_b\in G\\
             0\ne [z_{ij}]\in M_{a,b}(\C)}}
 \frac{\|[f(g_i^{-1}h_j)z_{ij}]\|_{S_p^{a\times b}}}
      {\|[z_{ij}]\|_{S_p^{a\times b}}}.
\end{equation}
Repetitions are allowed. Taking \(a=b=1\) gives
\(\|f\|_{L_\infty(G)}\le\mpn(f)\).

\newpage
\enlargethispage{.8\baselineskip}
The next proposition follows from work of Lafforgue and de la Salle
\cite[Theorems~1.19 and~2.5, Corollary~3.13]{LdS}.

\begin{proposition}\label{prop:transfer}
If \(L_p(\LG)\) has the OAP, there is a net \((f_i)\subset C_0(G)\) with
\begin{equation}\label{eq:net}
 \sup_i\mpn(f_i)<\infty,\qquad
 \lim_i\sup_{g\in K}|f_i(g)-1|=0,
 \quad\forall\,K\subset G\text{ compact}.
\end{equation}
\end{proposition}

\begin{proof}
We use \cite[Definition~2.2]{LdS}. Since \(\Gamma\) is a lattice in \(G\), we have
\begin{eqnarray*}
 L_p(\LG)\text{ has the OAP}
 &\overset{\text{Cor.~3.13}}{\Longrightarrow}&
 \Lambda^{\mathrm{Schur}}_{p,\mathrm{cb}}(\Gamma)=1\\[2pt]
 &\overset{\text{Thm.~2.5}}{\Longrightarrow}&
 \Lambda^{\mathrm{Schur}}_{p,\mathrm{cb}}(G)=1 .
\end{eqnarray*}
By definition, there is a net \((f_i)\) in the Fourier algebra
\(A(G)\subset C_0(G)\) converging to \(1\) uniformly on compact sets,
such that the Schur multipliers \((g,h)\mapsto f_i(g^{-1}h)\) on
\(S_p(L_2(G))\) have completely bounded norms at most \(2\).
Since Haar measure has full support, \cite[Theorem~1.19]{LdS}
gives the same bound on finite restrictions. Taking rectangular
corners bounds each quotient in \eqref{eq:finite} by \(2\) for
distinct points. Continuity of \(f_i\) and the absence of isolated
points in \(G\) give \(\mpn(f_i)\le2\) even with repetitions.
\end{proof}

From now on we work on \(G\). To contradict \eqref{eq:net}, we
seek uniform decay along a sequence of diagonal matrices. We first
average on both sides to control small translations.

Fix \(\eta\in C_c^\infty(G)\) with \(\eta\ge0\) and
\(\int_G\eta(a)\,da=1\), where \(da\) is Haar measure. Put
\begin{equation}\label{eq:smooth}
 F(g)=\int_{G^2}\eta(a)\eta(b)f(agb)\,da\,db,
 \qquad\forall\,g\in G,\quad\forall\,f\in C_0(G).
\end{equation}

\begin{lemma}\label{lem:smooth}
Let \(f\in C_0(G)\) with \(\mpn(f)<\infty\), and define \(F\) by
\eqref{eq:smooth}. Then \(F\in C_0(G)\), \(\mpn(F)\le\mpn(f)\), and
there is a neighbourhood \(\mathcal U\) of \(I\) in \(G\) such that
\begin{equation}\label{eq:lip}
 \sup_{g\in G}|F(LgR)-F(g)|
 \le C\mpn(f)\bigl(\mn{L-I}+\mn{R-I}\bigr),
 \quad\forall\,L,R\in\mathcal U .
\end{equation}
If \((f_i)\) satisfies \eqref{eq:net}, then the functions \(F_i\)
defined by \eqref{eq:smooth} satisfy \eqref{eq:net} as well.
\end{lemma}

\begin{proof}
Let \(S=\supp\eta\). Continuity follows by dominated convergence.
Since \(S\) is compact,
\[
 \begin{alignedat}{2}
 |F(g)|&\le\sup_{a,b\in S}|f(agb)|\longrightarrow0
 &\qquad &\text{as }g\to\infty,\\
 \sup_{g\in K}|F_i(g)-1|
 &\le\sup_{h\in SKS}|f_i(h)-1|\longrightarrow0
 &\qquad &\forall\,K\subset G\text{ compact}.
 \end{alignedat}
\]
Indeed, \(agb\in K\) and \(a,b\in S\) imply \(g\in S^{-1}KS^{-1}\).
For \(a,b,g,h\in G\), \(ag^{-1}hb=(ga^{-1})^{-1}(hb)\).
The triangle inequality in \eqref{eq:finite} gives
\[
 \mpn(F)\le\int_{G^2}\eta(a)\eta(b)\mpn(f)\,da\,db=\mpn(f).
\]
Since \(G\) is unimodular,
\[
 F(LgR)=\int_{G^2}\eta(aL^{-1})\eta(R^{-1}b)f(agb)\,da\,db,
 \qquad\forall\,L,R,g\in G .
\]
For \(L,R\) near \(I\), both translates have support in a fixed compact
set. On that set the derivatives with respect to \(L\) and \(R\)
are uniformly bounded. The mean value theorem in local coordinates
at \(I\), followed by integration, gives
\[
 \begin{alignedat}{2}
 \|\eta(\cdot L^{-1})-\eta\|_{L_1(G)}
 &\le C\mn{L-I},&\qquad &\forall\,L\in\mathcal U,\\
 \|\eta(R^{-1}\cdot)-\eta\|_{L_1(G)}
 &\le C\mn{R-I},&\qquad &\forall\,R\in\mathcal U .
 \end{alignedat}
\]
Subtracting \eqref{eq:smooth} and using \(\|\eta\|_{L_1(G)}=1\), we get
\begin{align*}
 \sup_{g\in G}|F(LgR)-F(g)|
 &\le\|f\|_{L_\infty(G)}\bigl(\|\eta(\cdot L^{-1})-\eta\|_{L_1(G)}
                 +\|\eta(R^{-1}\cdot)-\eta\|_{L_1(G)}\bigr)\\
 &\le C\mpn(f)\bigl(\mn{L-I}+\mn{R-I}\bigr),
 \quad\forall\,L,R\in\mathcal U .\qedhere
\end{align*}
\end{proof}

For \(H=(H_1,\ldots,H_n)\in\R^n\) with \(\sum_{i=1}^nH_i=0\), write
\[
 \D(H)=\diag(e^{H_1},\ldots,e^{H_n}),\qquad
 \gap(H)=\min_{1\le i<n}(H_i-H_{i+1}).
\]
Let \(e_1,\ldots,e_n\) be the standard basis of \(\R^n\). The change
of two adjacent entries described in the introduction is
\[
 \alpha_q=e_q-e_{q+1},\qquad
 \D(H+\alpha_q)=\D(H)\D(\alpha_q),\qquad\forall\,1\le q<n .
\]
Our only remaining estimate is the following proposition. We first
show how it implies Theorem~\ref{thm:main} and then prove it in
Section~\ref{sec:schur}.

\begin{proposition}\label{prop:step}
Let \(f,F\) be as in Lemma~\ref{lem:smooth}. There are \(C,c,T_0>0\),
depending only on \(d,\eta\), such that
\begin{equation}\label{eq:step}
 \begin{gathered}
 |F(\D(H+\alpha_q))-F(\D(H))|
 \le C e^{-c\gap(H)}\mpn(f),\\
 \forall\,1\le q<n,\quad\forall\,H\in\R^n,\
 \sum_{i=1}^n H_i=0,\ \gap(H)\ge T_0 .
 \end{gathered}
\end{equation}
\end{proposition}

To use \eqref{eq:step}, we need a sequence for which every gap grows.
We use the path in the proof of \cite[Lemma~4.10]{LdS}.
Put \(\varrho=(n-1,n-3,\ldots,1-n)\).

\begin{lemma}\label{lem:ray}
If \eqref{eq:step} holds, there is \(k_0\in\N\), independent of \(f\), such that
\begin{equation}\label{eq:ray}
 |F(\D(k\varrho))|\le Ce^{-ck}\mpn(f),
 \qquad\forall\,k\in\N,\ k\ge k_0 .
\end{equation}
\end{lemma}

\begin{proof}
We join \(k\varrho\) to \((k+1)\varrho\) by adding \(\alpha_q\)
exactly \(q(n-q)\) times for each \(q=1,\ldots,n-1\), in order.
Indeed,
\begin{eqnarray*}
 \left(\sum_{q=1}^{n-1}q(n-q)\alpha_q\right)_i
 &=& i(n-i)-(i-1)(n-i+1)\\
 &=& n+1-2i=\varrho_i,\qquad\forall\,1\le i\le n .
\end{eqnarray*}
At every intermediate point \(H\), \(\sum_{i=1}^nH_i=0\) and
\[
 \begin{alignedat}{2}
 \|H-k\varrho\|_{\ell_\infty^n}
 &\le \sum_{q=1}^{n-1}q(n-q)=\frac{n(n^2-1)}6,\\
 \gap(H)&\ge \gap(k\varrho)-2\|H-k\varrho\|_{\ell_\infty^n}
\ge 2k-\frac{n(n^2-1)}3 .
 \end{alignedat}
\]
Choose \(k_0\in\N\) with \(k_0\ge\max\{T_0,n(n^2-1)/3\}\).
Then \(\gap(H)\ge k\) for \(k\ge k_0\). Summing over the steps gives
\begin{equation}\label{eq:successive}
 \begin{aligned}
 |F(\D((k+1)\varrho))-F(\D(k\varrho))|
 &\overset{\mathclap{\eqref{eq:step}}}{\le}\;\;\sum_{q=1}^{n-1}q(n-q)Ce^{-ck}\mpn(f)\\
 &\le\;\; C'e^{-ck}\mpn(f),\quad\forall\,k\ge k_0 .
 \end{aligned}
\end{equation}
Since \(F\in C_0(G)\) and \(\mn{\D(j\varrho)}=e^{j(n-1)}\to\infty\),
\begin{align*}
 |F(\D(k\varrho))|
 &=\lim_{N\to\infty}|F(\D(k\varrho))-F(\D(N\varrho))|\\
 &\le\sum_{j=k}^{\infty}|F(\D((j+1)\varrho))-F(\D(j\varrho))|\\
 &\overset{\mathclap{\eqref{eq:successive}}}{\le} C'\mpn(f)\sum_{j=k}^\infty e^{-cj}
 =\frac{C'e^{-ck}}{1-e^{-c}}\mpn(f),\qquad\forall\,k\ge k_0 .
 \qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Proposition~\ref{prop:step}]
Suppose \(L_p(\LG)\) has the OAP. Choose \((f_i)\) as in
Proposition~\ref{prop:transfer} and define \(F_i\) by \eqref{eq:smooth}
using the same \(\eta\) for all \(i\). Fix \(k\ge k_0\) as in
Lemma~\ref{lem:ray}. Then
\begin{eqnarray*}
 1 &\overset{\text{Lem.~\ref{lem:smooth}}}{=}&
 \lim_i |F_i(\D(k\varrho))|\\
 &\overset{\eqref{eq:ray}}{\le}& Ce^{-ck}\sup_i\mpn(f_i).
\end{eqnarray*}
By \eqref{eq:net}, \(\sup_i\mpn(f_i)<\infty\). Hence
\(1\le\lim_{k\to\infty}Ce^{-ck}\sup_i\mpn(f_i)=0\), a contradiction.
\end{proof}

\section{Schur multipliers on \texorpdfstring{\(\SL_n(\R)\)}{SLn(R)}}\label{sec:schur}

To prove \eqref{eq:step}, we shall approximate the two values of \(F\)
by averages over two nearby level sets. We first specify the averages
and the bound we need. Put
\[
 Q=\left[-\frac1{4\sqrt m},\frac1{4\sqrt m}\right]^m,\qquad
 X=Q\times[-1/2,1/2].
\]
We use Lebesgue measure and denote the measure of a set \(E\) by \(|E|\).
Let \(U,V:X\to G\) be continuous. For \(F\in C_0(G)\) define
\begin{equation}\label{eq:avg}
 \mathcal B_\delta(F)=\frac2{|Q|^2}\int_{Q^2}\int_{-1/4}^{1/4}
 F\bigl(U(x,s)V(y,\delta-s-x\cdot y)\bigr)\,ds\,dx\,dy,
 \quad\forall\,0<\delta\le\tfrac1{16}.
\end{equation}
The point at which \(V\) is evaluated belongs to \(X\), since
\begin{equation}\label{eq:interior}
 \begin{gathered}
 |\delta-s-x\cdot y|
 \le |\delta|+|s|+\sum_{\ell=1}^m |x_\ell y_\ell|
 \le\tfrac1{16}+\tfrac14+\tfrac1{16}=\tfrac38,\\
 \forall\,x,y\in Q,\quad\forall\,|s|\le\tfrac14,\quad
 \forall\,0<\delta\le\tfrac1{16}.
 \end{gathered}
\end{equation}

\begin{lemma}\label{lem:avg}
For all continuous \(U,V:X\to G\) and all \(F\in C_0(G)\) with
\(\mpn(F)<\infty\),
\begin{equation}\label{eq:avgdiff}
 |\mathcal B_\delta(F)-\mathcal B_{\delta'}(F)|
 \le C_d\mpn(F)|\delta-\delta'|^{(d-2)/(2d)},
 \qquad\forall\,0<\delta,\delta'\le\tfrac1{16}.
\end{equation}
The constant \(C_d\) depends only on \(d\).
\end{lemma}

The independence of \(C_d\) from \(U,V\) is essential because the maps
will depend on \(H\). We separate the use of the Schur multiplier
norm from the estimate of the Fourier coefficients.

\begin{lemma}\label{lem:kernel}
Let \(F,U,V\) be as in Lemma~\ref{lem:avg}. Put
\[
 K(x,s;y,t)=F(U(x,s)V(y,t)),\qquad
 \forall\,(x,s),(y,t)\in X .
\]
Write \(K\odot D\) for the operator obtained by multiplying
the kernel of \(D\) by \(K\). Then
\begin{equation}\label{eq:kernel}
 \sn{K\odot D}{p}\le\mpn(F)\sn{D}{p},
 \qquad\forall\,D\in S_2(L_2(X)).
\end{equation}
\end{lemma}

\begin{proof}
On two disjoint copies \(X_1,X_2\) of \(X\), set
\[
 W(z)=
 \begin{cases}
 U(z)^{-1},&z\in X_1,\\
 V(z),&z\in X_2 .
 \end{cases}
\]
For any \(a\in\N\), \(z_1,\ldots,z_a\in X_1\sqcup X_2\), and
\([b_{ij}]\in M_a(\C)\),
\[
 \|[F(W(z_i)^{-1}W(z_j))b_{ij}]\|_{S_p^{a\times a}}
 \leby{eq:finite}\mpn(F)\|[b_{ij}]\|_{S_p^{a\times a}} .
\]
The kernel \((z,w)\mapsto F(W(z)^{-1}W(w))\) is continuous.
By \cite[Theorem~1.19]{LdS}, the same multiplier bound holds on
\(S_p(L_2(X_1\sqcup X_2))\). Apply it to
\(\left(\begin{smallmatrix}0&D\\0&0\end{smallmatrix}\right)\).
The upper right block of the image is \(K\odot D\), proving
\eqref{eq:kernel}.
\end{proof}

To estimate the difference of the averages, we expand in the
last variable \(t\). Each nonzero frequency gives an operator on
\(L_2(Q)\). For a bounded self-adjoint operator \(x\) we write
\(e^x_I=\mathbf1_I(x)\) for the spectral projection of \(x\)
associated with an interval \(I\subset\R\).

\begin{lemma}\label{lem:fourier}
Define \(R_j:L_2(Q)\to L_2(Q)\) by
\[
 (R_jv)(x)=\int_Q e^{2\pi ijx\cdot y}v(y)\,dy,
 \quad\forall\,x\in Q,\quad\forall\,v\in L_2(Q),\quad
 \forall\,j\in\Z\setminus\{0\}.
\]
Then
\begin{equation}\label{eq:fourier}
 \|R_j\|_{S_p(L_2(Q))}^p\le |Q|^2|j|^{-\sigma},
 \qquad \sigma=\frac{m(p-2)}2=\frac{2d-3}{d-1},
 \quad\forall\,j\in\Z\setminus\{0\}.
\end{equation}
\end{lemma}

\begin{proof}
Extend \(v\) by zero to \(\R^m\). For \(\xi\in\R^m\), let
\(\widehat v(\xi)=\int_Q e^{-2\pi i\xi\cdot y}v(y)\,dy\).
By Plancherel's theorem \cite[Theorem~2.2.14(4), pp.~103--104]{Graf},
\[
 \begin{alignedat}{2}
 \|R_jv\|_{L_2(Q)}^2
 &= \int_Q|\widehat v(-jx)|^2\,dx
 &\quad &{}=|j|^{-m}\int_{-jQ}|\widehat v(\xi)|^2\,d\xi\\
 &\le |j|^{-m}\|\widehat v\|_{L_2(\R^m)}^2
 &\quad &{}=|j|^{-m}\|v\|_{L_2(Q)}^2,\quad\forall\,v\in L_2(Q).
 \end{alignedat}
\]
By the spectral theorem and \(p>2\),
\begin{eqnarray*}
 \|R_j\|_{B(L_2(Q))}\le |j|^{-m/2}
 &\Longrightarrow& e^{|R_j|}_{(|j|^{-m/2},\infty)}=0\\
 &\Longrightarrow& |R_j|^p\le |j|^{-m(p-2)/2}|R_j|^2,
 \quad\forall\,j\in\Z\setminus\{0\}.
\end{eqnarray*}
Consequently,
\begin{align*}
 \|R_j\|_{S_p(L_2(Q))}^p
 &=\Tr_{L_2(Q)}(|R_j|^p)\\
 &\le |j|^{-\sigma}\|R_j\|_{S_2(L_2(Q))}^2\\
 &=|j|^{-\sigma}\int_{Q^2}|e^{2\pi ijx\cdot y}|^2\,dx\,dy\\
 &=|Q|^2|j|^{-\sigma},\qquad\forall\,j\in\Z\setminus\{0\}.
 \qedhere
\end{align*}
\end{proof}

Let \(\T=\R/\Z\) with normalized Haar measure. We identify
\(L_2(X)\) with \(L_2(Q\times\T)\) by using \([-1/2,1/2)\)
as a fundamental interval. The Fej\'er kernels satisfy
\cite[(3.1.15)]{Graf}
\begin{equation}\label{eq:Fejer}
 \begin{aligned}
 P_N(v)&=\frac1{N+1}\left|\sum_{\ell=0}^N e^{2\pi i\ell v}\right|^2
 =\sum_{|j|\le N}\left(1-\frac{|j|}{N+1}\right)e^{2\pi ijv},\\
 P_N(v)&=P_N(-v)\ge0,\qquad \int_{\T}P_N(t)\,dt=1,
 \qquad\forall\,v\in\T,\quad\forall\,N\in\N .
 \end{aligned}
\end{equation}
For \(0<\delta,\delta'\le1/16\) let \(D_N\) be the operator on
\(L_2(X)\) with kernel
\begin{equation}\label{eq:DNkernel}
 \begin{gathered}
 D_N(x,s;y,t)
 =P_N(s+t+x\cdot y-\delta)-P_N(s+t+x\cdot y-\delta'),\\
 \forall\,(x,s),(y,t)\in X,\quad\forall\,N\in\N .
 \end{gathered}
\end{equation}

\begin{lemma}\label{lem:DN}
With \(D_N\) as in \eqref{eq:DNkernel},
\begin{equation}\label{eq:DN}
 \sn{D_N}{p}\le C_d|\delta-\delta'|^{(d-2)/(2d)},
 \qquad\forall\,N\in\N,\quad\forall\,0<\delta,\delta'\le\tfrac1{16}.
\end{equation}
\end{lemma}

\begin{proof}
We may assume \(h=|\delta-\delta'|>0\).
For \(v\in L_2(Q)\) and \(0<|j|\le N\), orthogonality in \(t\)
and \eqref{eq:Fejer} give
\[
 \begin{gathered}
 \int_X D_N(x,s;y,t)v(y)e^{-2\pi ijt}\,dy\,dt\\
 {}=\left(1-\frac{|j|}{N+1}\right)
 \bigl(e^{-2\pi ij\delta}-e^{-2\pi ij\delta'}\bigr)
 e^{2\pi ijs}(R_jv)(x),\qquad\forall\,(x,s)\in X .
 \end{gathered}
\]
The integral is zero for \(j=0\) and for \(|j|>N\).
For the remaining terms, we use
\[
 |e^{-2\pi ij\delta}-e^{-2\pi ij\delta'}|
 =2|\sin(\pi jh)|\le\min\{2,2\pi |j|h\},
 \qquad\forall\,j\in\Z .
\]
The input spaces \(L_2(Q)e^{-2\pi ijt}\) are mutually orthogonal,
as are the output spaces \(L_2(Q)e^{2\pi ijs}\).
Thus \(D_N^*D_N\) is block diagonal. Taking the trace of
\((D_N^*D_N)^{p/2}\) gives
\begin{eqnarray*}
 \sn{D_N}{p}^p
 &=& \sum_{0<|j|\le N}\left(1-\frac{|j|}{N+1}\right)^p
 |e^{-2\pi ij\delta}-e^{-2\pi ij\delta'}|^p
 \|R_j\|_{S_p(L_2(Q))}^p\\
 &\leby{eq:fourier}& 2|Q|^2\sum_{j=1}^N j^{-\sigma}
             \min\{2,2\pi jh\}^p\\
 &\le& C_d\left(h^p\sum_{1\le j\le h^{-1}}j^{p-\sigma}
             +\sum_{j>h^{-1}}j^{-\sigma}\right).
\end{eqnarray*}
Since \(1<\sigma<2<p\) by \eqref{eq:power} and \(0<h\le1/16\),
\[
 \begin{alignedat}{2}
 h^p\sum_{1\le j\le h^{-1}}j^{p-\sigma}
 &\le h^p h^{-1} h^{\sigma-p} &\quad &{}=h^{\sigma-1},\\
 \sum_{j>h^{-1}}j^{-\sigma}
 &\le \int_{\lfloor h^{-1}\rfloor}^{\infty} t^{-\sigma}\,dt
 &\quad &{}\le\frac{2^{\sigma-1}}{\sigma-1}h^{\sigma-1}.
 \end{alignedat}
\]
Taking \(p\)-th roots yields
\[
 \sn{D_N}{p}\le C_d h^{(\sigma-1)/p}
 =C_d h^{(d-2)/(2d)},\qquad\forall\,N\in\N .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:avg}]
Let \(K\) be the kernel in Lemma~\ref{lem:kernel}.
Since \(D_N\) has a continuous kernel on the compact set \(X^2\),
we have \(D_N\in S_2(L_2(X))\) for every \(N\in\N\).
For fixed \(x,y\in Q\), \(|s|\le1/4\) and \(u\in\{\delta,\delta'\}\),
\eqref{eq:interior} places \(u-s-x\cdot y\) in \((-1/2,1/2)\).
The periodic extension of \(t\mapsto K(x,s;y,t)\) is continuous there.
By Fej\'er's theorem \cite[Theorem~3.3.1]{Graf},
\begin{eqnarray*}
 \lim_{N\to\infty}\int_{-1/2}^{1/2}
 K(x,s;y,t)P_N(s+t+x\cdot y-u)\,dt
 &=& K(x,s;y,u-s-x\cdot y)\\
 &=& F\bigl(U(x,s)V(y,u-s-x\cdot y)\bigr).
\end{eqnarray*}
By \eqref{eq:Fejer}, the modulus of each integral is at most
\(\|F\|_{L_\infty(G)}\). Set \(Y=Q\times[-1/4,1/4]\).
Using dominated convergence in \eqref{eq:avg}, we obtain
\begin{eqnarray*}
 \frac{|Q|^2}{2}\,|\mathcal B_\delta(F)-\mathcal B_{\delta'}(F)|
 &=& \lim_{N\to\infty}
 \big|\langle(K\odot D_N)\mathbf1_X,\mathbf1_Y\rangle_{L_2(X)}\big|\\
 &\le& |X|^{1/2}|Y|^{1/2}\sup_{N\ge1}
 \|K\odot D_N\|_{B(L_2(X))}\\
 &\le& \frac{|Q|}{\sqrt2}\sup_{N\ge1}\sn{K\odot D_N}{p}\\
 &\leby{eq:kernel}& \frac{|Q|}{\sqrt2}\mpn(F)\sup_{N\ge1}\sn{D_N}{p}\\
 &\leby{eq:DN}& C_d\mpn(F)|\delta-\delta'|^{(d-2)/(2d)} .
\end{eqnarray*}
Divide by \(|Q|^2/2\) to obtain \eqref{eq:avgdiff}.
\end{proof}

\newpage
It remains to choose \(U,V\) so that the two averages in
\eqref{eq:avgdiff} approximate \(F(\D(H))\) and \(F(\D(H+\alpha_q))\).
We first put the scalar \(s+t+x\cdot y\) and its reciprocal in the
\(q\)-th and \((q+1)\)-st diagonal positions.

\begin{lemma}\label{lem:factor}
For each \(1\le q<n\) there are continuous maps \(A,B:X\to G\)
such that for all \((x,s),(y,t)\in X\) with
\(0<u=s+t+x\cdot y\le1\),
\begin{equation}\label{eq:ldu}
 A(x,s)B(y,t)=L\D((\log u)\alpha_q)R,\qquad
 \max_{1\le i,j\le n}\{|L_{ij}|,|R_{ij}|\}\le u^{-1},
\end{equation}
where \(L\) is lower triangular, \(R\) is upper triangular and all
diagonal entries of \(L,R\) are \(1\).
\end{lemma}

\begin{proof}
Use blocks of sizes \(q-1,1,1,n-q-1\). Number the four block
rows in this order, even when the first or last block is empty. For
\(q=1\) omit the first block and for \(q=n-1\) omit the last. Write \(x=(x_1,x_2)\) and \(y=(y_1,y_2)\) in column blocks,
where \(x_1,y_1\in\R^{q-1}\) and \(x_2,y_2\in\R^{n-q-1}\). Define
\[
 \begin{alignedat}{2}
 A(x,s)&=\begin{pmatrix}
 I&x_1&0&0\\0&s&1&x_2^\top\\0&-1&0&0\\0&0&0&I
 \end{pmatrix},&\qquad &\forall\,(x,s)\in X,\\
 B(y,t)&=\begin{pmatrix}
 I&0&0&0\\0&1&0&0\\-y_1^\top&t&1&0\\0&y_2&0&I
 \end{pmatrix},&\qquad &\forall\,(y,t)\in X .
 \end{alignedat}
\]
Here \(I\) denotes the identity matrix of the indicated size.
The determinants are
\[
 \det A(x,s)=\det\begin{pmatrix}s&1\\-1&0\end{pmatrix}
 =1=\det B(y,t),\qquad\forall\,(x,s),(y,t)\in X .
\]
Multiplication gives
\[
 A(x,s)B(y,t)=
 \begin{pmatrix}
 I&x_1&0&0\\-y_1^\top&s+t+x_2^\top y_2&1&x_2^\top\\
 0&-1&0&0\\0&y_2&0&I
 \end{pmatrix},\qquad\forall\,(x,s),(y,t)\in X .
\]
Adding \(y_1^\top\) times the first block row to the second replaces
\(-y_1^\top\) by zero and the next entry by
\[
 s+t+x_2^\top y_2+y_1^\top x_1=s+t+x\cdot y=u .
\]
Add \(1/u\) times the new second block row to the third and subtract
\(y_2/u\) times the new second block row from the fourth. Adding
\(y_2\) times the new third block row to the fourth gives
\[
 \begin{pmatrix}
 I&x_1&0&0\\0&u&1&x_2^\top\\0&0&1/u&x_2^\top/u\\0&0&0&I
 \end{pmatrix}
 =\D((\log u)\alpha_q)R .
\]
Reversing the row operations gives \eqref{eq:ldu} with
\[
 L=\begin{pmatrix}
 I&0&0&0\\-y_1^\top&1&0&0\\0&-1/u&1&0\\0&y_2/u&-y_2&I
 \end{pmatrix},\quad
 R=\begin{pmatrix}
 I&x_1&0&0\\0&1&1/u&x_2^\top/u\\0&0&1&x_2^\top\\0&0&0&I
 \end{pmatrix}.
\]
The entry bound follows from
\(\max\{\|x\|_{\ell_\infty^m},\|y\|_{\ell_\infty^m}\}\le1\)
and \(u^{-1}\ge1\).
\end{proof}

\newpage
\setlength{\abovedisplayskip}{6pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 3pt}
The diagonal entries of \(L\) and \(R\) are already \(1\).
To apply \eqref{eq:lip} we must make their other entries small.
Conjugation by a diagonal matrix has opposite effects on entries
above and below the diagonal.

\begin{lemma}\label{lem:error}
Let \(A,B\) be as in Lemma~\ref{lem:factor}. For
\(H'\in\R^n\) with \(\sum_{i=1}^nH'_i=0\) and \(\gap(H')>0\), set
\[
 D=\D(H'/2),\qquad U(x,s)=DA(x,s),\quad V(y,t)=B(y,t)D,
 \quad\forall\,(x,s),(y,t)\in X .
\]
There is \(\varepsilon>0\), depending only on \(d,\eta\), such that
for \(f,F\) as in Lemma~\ref{lem:smooth},
\begin{equation}\label{eq:error}
 \begin{gathered}
 |\mathcal B_u(F)-F(\D(H'+(\log u)\alpha_q))|
 \le C\mpn(f)\frac{e^{-\gap(H')/2}}u,\\
 \forall\,0<u\le\tfrac1{16},\quad e^{-\gap(H')/2}\le\varepsilon u .
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
For \(x,y\in Q\) and \(|s|\le1/4\), put \(t=u-s-x\cdot y\).
By \eqref{eq:interior}, \((y,t)\in X\). Hence
\begin{eqnarray*}
 U(x,s)V(y,t)
 &\eqby{eq:ldu}& DL\D((\log u)\alpha_q)RD\\
 &=& (DLD^{-1})\D(H'+(\log u)\alpha_q)(D^{-1}RD).
\end{eqnarray*}
To apply \eqref{eq:lip}, we estimate \(DLD^{-1}-I\) below the
diagonal and \(D^{-1}RD-I\) above it. We have
\[
 H'_j-H'_i
 =\sum_{\ell=j}^{i-1}(H'_\ell-H'_{\ell+1})
 \ge(i-j)\gap(H')\ge\gap(H'),\qquad \forall\,1\le j<i\le n .
\]
Consequently,
\[
 \begin{alignedat}{3}
 |(DLD^{-1})_{ij}|
 &=e^{(H'_i-H'_j)/2}|L_{ij}|
 &\quad &{}\leby{eq:ldu}e^{-\gap(H')/2}/u,&\qquad &\forall\,1\le j<i\le n,\\
 |(D^{-1}RD)_{ij}|
 &=e^{(H'_j-H'_i)/2}|R_{ij}|
 &\quad &{}\leby{eq:ldu}e^{-\gap(H')/2}/u,&\qquad &\forall\,1\le i<j\le n .
 \end{alignedat}
\]
For an arbitrary matrix we use
\[
 \mn{M}\le\|M\|_{S_2^{n\times n}}
 =\left(\sum_{i,j=1}^n|M_{ij}|^2\right)^{1/2}
 \le n\max_{1\le i,j\le n}|M_{ij}|,\qquad\forall\,M\in M_n(\R).
\]
Since both triangular factors have diagonal entries equal to \(1\),
\[
 \mn{DLD^{-1}-I}+\mn{D^{-1}RD-I}
 \le 2n\,e^{-\gap(H')/2}/u\le 2n\varepsilon .
\]
Choose \(\varepsilon>0\) so that
\(\{M\in G:\mn{M-I}\le 2n\varepsilon\}\subset\mathcal U\).
The preceding bound gives
\[
 DLD^{-1},\,D^{-1}RD\in\mathcal U,\qquad
 \forall\,x,y\in Q,\quad\forall\,|s|\le\tfrac14 .
\]
Since the average in \eqref{eq:avg} has total mass \(1\),
\begin{align*}
 &|\mathcal B_u(F)-F(\D(H'+(\log u)\alpha_q))|\\
 &\qquad\leby{eq:avg}
 \sup_{\substack{x,y\in Q\\ |s|\le1/4}}
 |F(U(x,s)V(y,u-s-x\cdot y))-F(\D(H'+(\log u)\alpha_q))|\\
 &\qquad\leby{eq:lip} C\mpn(f)e^{-\gap(H')/2}/u .\qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:step}]
Fix \(1\le q<n\) and \(H\in\R^n\) with \(\sum_{i=1}^nH_i=0\).
Suppose \(T=\gap(H)>0\). To use \eqref{eq:avgdiff} we need the same
maps \(U,V\) for both averages. By \eqref{eq:error}, it suffices to
choose two small levels whose logarithms differ by \(1\), while
keeping \(\gap(H')\) large. Set
\[
 \delta=e^{-T/8},\qquad\delta'=e\delta,\qquad
 H'=H+\tfrac{T}{8}\alpha_q .
\]
The two levels satisfy
\begin{equation}\label{eq:levels}
 \begin{aligned}
 H'+(\log\delta)\alpha_q &= H,\\
 H'+(\log\delta')\alpha_q &= H+\alpha_q .
 \end{aligned}
\end{equation}
The consecutive differences satisfy
\[
 H'_i-H'_{i+1}=H_i-H_{i+1}+\frac T8
 \begin{cases}
  2,&i=q,\\
  -1,&|i-q|=1,\\
  0,&|i-q|\ge2 ,
 \end{cases}
 \qquad \forall\,1\le i<n .
\]
Thus \(\gap(H')\ge7T/8\). Choose \(T_0>0\) so large that
\(e^{1-T_0/8}\le1/16\) and \(e^{-5T_0/16}\le\varepsilon\)
for the \(\varepsilon\) of Lemma~\ref{lem:error}. Then
\[
 \frac{e^{-\gap(H')/2}}{u}\le e^{-7T/16}e^{T/8}
 =e^{-5T/16}\le\varepsilon,
 \qquad\forall\,u\in\{\delta,\delta'\},\quad\forall\,T\ge T_0 .
\]
Use the same \(U,V\) from Lemma~\ref{lem:error} for both levels.
By \eqref{eq:levels} and \eqref{eq:error},
\begin{eqnarray*}
 |F(\D(H))-\mathcal B_\delta(F)|
 &\le& Ce^{-5T/16}\mpn(f),\\
 |F(\D(H+\alpha_q))-\mathcal B_{\delta'}(F)|
 &\le& Ce^{-5T/16}\mpn(f).
\end{eqnarray*}
Set \(c=(d-2)/(16d)>0\). Since \(\mpn(F)\le\mpn(f)\) and
\(\delta'-\delta=(e-1)e^{-T/8}\),
\begin{eqnarray*}
 |F(\D(H+\alpha_q))-F(\D(H))|
 &\le& 2Ce^{-5T/16}\mpn(f)
             +|\mathcal B_{\delta'}(F)-\mathcal B_\delta(F)|\\
 &\leby{eq:avgdiff}& 2Ce^{-5T/16}\mpn(f)
       +C_d\mpn(F)|\delta'-\delta|^{(d-2)/(2d)}\\
 &\le& C'\mpn(f)\bigl(e^{-5T/16}+e^{-(d-2)T/(16d)}\bigr)\\
 &\le& 2C'e^{-cT}\mpn(f),\qquad \forall\,T\ge T_0 .
\end{eqnarray*}
This proves \eqref{eq:step} and completes the proof of
Theorem~\ref{thm:main}.
\end{proof}

\section*{AI Declaration}
On December 5, 2026, the author used ChatGPT 6.2 Astra to obtain
a counterexample to the second part of de la Salle's Question~1.1
for \(d=3\) and \(p=14/5 \in [3/2,3]\). The author subsequently used ChatGPT 6.3
Astra to prove the endpoint result at \(p=2d/(d-1)\) for every
integer \(d\ge3\). Both models also assisted in revising the mathematical
arguments and improving the language of the manuscript.


\begin{thebibliography}{9}
\raggedright
\setlength{\itemsep}{2pt}

\bibitem{dLdS}
T.~de Laat and M.~de la Salle,
\emph{Approximation properties for noncommutative \(L^p\)-spaces
of high rank lattices and nonembeddability of expanders},
\href{https://doi.org/10.1515/crelle-2015-0043}{J. Reine Angew. Math.
\textbf{737} (2018), 49--69}.

\bibitem{question}
M.~de la Salle,
\emph{Kakeya conjecture and high-rank lattice von Neumann algebras},
preprint (2026),
\href{https://arxiv.org/abs/2602.14623v1}{arXiv:2602.14623v1}.

\bibitem{Graf}
L.~Grafakos, \emph{Classical Fourier Analysis}, 2nd ed.,
Graduate Texts in Mathematics \textbf{249},
\href{https://doi.org/10.1007/978-0-387-09432-8}{Springer, New York, 2008}.

\bibitem{LdS}
V.~Lafforgue and M.~de la Salle,
\emph{Noncommutative \(L^p\)-spaces without the completely bounded
approximation property},
\href{https://doi.org/10.1215/00127094-1443478}{Duke Math. J.
\textbf{160} (2011), no.~1, 71--116}.

\bibitem{LL}
X.~Lai and S.~Liu,
\emph{Completely contractive approximation on noncommutative
\(L^p\)-spaces of \(\SL_3\) lattices}, preprint (2026),
\href{https://hexagonmath.org/2612.04201v2}{Hexagon:2612.04201v2}.

\bibitem{Parcet}
J.~Parcet,
\emph{The impact of Schur multipliers in harmonic analysis and operator algebras},
in \href{https://doi.org/10.1137/25M1803371}{Proceedings of the
International Congress of Mathematicians 2026, Vol.~4},
SIAM, Philadelphia, 2026, 730--750.

\end{thebibliography}
\end{document}